\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcounter{record}
\theoremstyle{plain}
\newtheorem{recordtheorem}[record]{Theorem}

\AtBeginEnvironment{recordtheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{recordlemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{recordcorollary}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Undecidability of quantum entropy realization and recognition of the closed cone}}
\title[Recognizing quantum entropies]{Undecidability of quantum entropy realization and recognition of the closed cone}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
It is undecidable whether a primitive exposed integer ray of the symmetric submodular cone admits a finite quantum realization at any positive scale. Values through order three suffice, with singletons one, pairs two and maximum three. Neither dimension nor first scale admits a computable bound. Implication of four-site conditional independence tests is also undecidable.

Membership in the closed quantum entropy cone is not computably enumerable, even for entries at most six. This persists on one fixed order at least two and on pairs of a connected four-regular bipartite graph of logarithmic girth. With varying party count, the shortest integer separating inequalities for excluded data have no computable length bound. The witnesses can be arbitrarily close, beyond any computable tolerance, to rational data realizable after scaling in every integer base.
\end{abstract}
\maketitle
\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part-Finite-recognition]{Undecidable quantum entropy rays and four-site independence tests} & \pageref{part-Finite-recognition}\\
II. & \hyperref[part-Stabilizer-closure]{Exposed stabilizer entropy rays with no quantum realization} & \pageref{part-Stabilizer-closure}\\
III. & \hyperref[part-Quantum-recognition]{Undecidability of membership in the closed quantum entropy cone} & \pageref{part-Quantum-recognition}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\Needspace{14\baselineskip}
\begingroup
\def\theHsection{I.\arabic{section}}
\def\theHmaintheorem{I.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{I.\arabic{figure}}
\def\theHtable{I.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{I.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{I. Undecidable quantum entropy rays and four-site independence tests}{chapterI}
\phantomsection\label{part-Finite-recognition}
\markboth{Eren Ercan}{Part I}
\begin{center}
{\scshape Part I}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Undecidable quantum entropy rays and four-site independence tests\end{minipage}
\end{center}

\enlargethispage{3pt}\section{An undecidable problem on integer rays}
\begin{recordtheorem}\label{Finite-recognition:statement1}
There is no algorithm to decide whether a positive multiple of a given integral table is the entropy vector of a finite-dimensional quantum state. This holds under all of the following restrictions together.
\begin{itemize}
\item The table is symmetric, vanishes on the empty set and spans an exposed extreme ray of the polyhedral cone of normalized symmetric submodular tables.
\item Its maximum is three, its singleton entries are one and its pair entries are two.
\item In the positive case, a pure stabilizer realization exists at some scale for every sufficiently large prime characteristic. In the negative case no finite-dimensional state realizes any positive multiple.
\end{itemize}
There is no total computable upper bound, in terms of the number of parties, for the least local dimension needed on the positive instances, even allowing arbitrary states in seeking a smaller realization. The least positive scale in bits also has no computable upper bound. Even prescribing just the one-, two- and three-site entries up to a common positive scale is undecidable. The state in this last test may be mixed.
\end{recordtheorem}

\begin{recordtheorem}\label{Finite-recognition:statement2}
The following implication problem is undecidable for finite-dimensional quantum states. Each premise says that two individual sites have zero conditional mutual information given at most two other sites. The conclusion says that a specified pair of sites has zero mutual information. The same reduction works if the state must be pure, or if only diagonal states are tested. Under the promise that failure has pure stabilizer witnesses in all sufficiently large prime characteristics, the problem is still undecidable.
\end{recordtheorem}

The first theorem asks which input rays meet the set of entropy vectors. A claim about membership in the closure requires a different argument. The second theorem uses only disjoint systems. In particular the classical convention of testing whether a variable is independent of itself given others has no role in the quantum input.

\section{Classical input to the reductions}\label{argument:Finite-recognition:statement1}
Use \href{https://arxiv.org/pdf/2206.03465}{Kühne and Yashfe, Definition 3.7, Theorems 4.4, 5.4 and 7.1–7.3}. Their reduction from the uniform word problem for finite groups computes a finite list of simple rank-three partial Dowling geometries. In one case some member has a multilinear representation over the complex numbers. In the other, none has a positive multiple of its rank realized by finite random variables. Thus even a separator taking the correct answer on these two classes and either answer on intermediate inputs would solve the word problem by disjunction over the list. A procedure given only on promised inputs also suffices for the versions below with the finite-list qualification explained at the end.

Such a geometry has a distinguished basis of three points. Each of its three side lines contains the two corresponding basis points and $m$ other points. Here $m$ is the number of generator symbols, including the identity. These lines cover the ground set $E$. Any two points on a line span its other points. The matroid is connected because the side triangles link every point to the basis. We may use $m \ge  10$. A finite set of smaller geometries can be handled by hard-coded answers. Equivalently, the existence of an algorithm for all larger inputs would imply one for all inputs by a finite change.

A complex multilinear representation with block dimension $d$ has matrices whose subfamily ranks are $d$ times matroid rank. Impose the required zero minors and choose one nonzero minor of the specified rank for each nonempty subfamily, adjoining a variable for its inverse. These integer polynomial equations have a solution over the algebraic numbers by the Nullstellensatz. Clear a common denominator in the number field. Reduction at a prime ideal above any rational prime avoiding that denominator preserves the equations. Restrict scalars from the finite residue field to the prime field. This gives a multilinear realization over the prime field with a common new block dimension. Applying the maps to a uniform input gives a joint law. The uniform superposition on a linear subspace is a stabilizer state, stabilized by translations by its elements and phases from the annihilator.

\section{The table on the original points}
With $R$ the rank of the geometry put
\[
f(X)=\min\{R(X),R(E\setminus X)\}.
\]
Every partition has a spanning side. Otherwise two lines cover $E$, which is impossible since each side line has more than two points, and a different line meets it at most once. Every set of at most six points has spanning complement. For a set of size at most six, $f$ equals rank. It is submodular. If the smaller rank for each of two arguments is on the displayed side, use ordinary rank submodularity. If both are opposite, use complements. In the mixed case with displayed $X$ and reversed $Y$, use $R(X) \ge  R(X\cap Y)$ and $R(E\setminus Y) \ge  R(E\setminus (X\cup Y))$.

Whenever a finite joint law realizes $tR$, each spanning side determines the entire tuple by zero conditional entropy. Form the pure vector with amplitudes the square roots of the probabilities, in the label basis on the original sites. In any partition trace out a spanning side. The remaining marginal is diagonal because distinct words differ on that side. Its entropy is $t$ times its rank. This gives $tf$. A linear law gives the stabilizer realization above.

\section{Reading the labels in an arbitrary state}
Assume the marginal entropies through order three equal $tR$ with $t > 0$. At every point $i$ there are at least two distinct lines containing two further points each. At a basis point take its two side lines. At a nonbasis point take its side and the transversal triple given by the inverse relation in the symmetric triangular presentation, using the identity triple for the identity symbol. These are precisely the lines in Definitions $3.1$ and $3.7$ of Kühne and Yashfe.

Take pairs $P$ and $Q$ on two different such lines through $i$, omitting $i$. They are disjoint. Write $Q=\{u,v\}$. The triple $P$ together with $u$ has rank three. Adjoin $i$ and then $v$. Each entropy increment is at most zero by strong subadditivity, since $i$ is determined in entropy by $P$ and $v$ by $\{i,u\}$. Each increment is also at least zero by weak monotonicity. Indeed for the point $j$ being added choose two other points $D$ on its long side outside all five points. For the current set $X$ one has
\[
S(j\mid X)\ge -S(j\mid D)=0.
\]
Consequently $S(iPQ) = 3t$. The same argument for adding $i$ to $PQ$, using $P$ for the upper bound, gives $S(PQ) = 3t$. Hence $I(P:Q\mid i) = 0$ and $I(P:Q) = t$. Distinct lines are essential in this calculation.

By \href{https://arxiv.org/pdf/quant-ph/0304007}{Hayden, Jozsa, Petz and Winter, Theorem 6}, $i$ decomposes into orthogonal blocks labelled by $J$, and $P,Q$ are independent conditional on $J$. Consequently
\[
t=I(P:Q)\le \min\{I(P:J),I(Q:J)\}\le H(J)\le S(i)=t.
\]
Each block at $i$ is pure and the states on $P$ belonging to distinct labels have orthogonal supports, as do those on $Q$. For the latter property use equality in the entropy of mixing bound. For instance refine each mixed component into its spectral ensemble. Equality says that dephasing the Gram matrix of all weighted eigenvectors preserves entropy, so this Gram matrix is diagonal. The marginal on $i,P$ therefore has pure orthogonal records at $i$ and perfectly distinguishable records at $P$.

This fixes a unique basis of lines on the support at $i$. Indeed the image of all linear functionals on the $P$ factor of the marginal is exactly the span of the rank-one record projectors. Its minimal projections are intrinsic. Choose a fixed reference pair $P$ for $i$ and use this basis.

For any other pair $U$ spanning $i$ choose one of $P,Q$ lying on a different line from $U$. Applying the same proof with this chosen pair and $U$ gives the same basis at $i$, since the marginal with the chosen pair fixes its rank-one projections. Thus every three-point circuit marginal is diagonal on each of its sites in the fixed bases. In fact the marginal on $i$ and the chosen pair is a direct sum of products, because conditional on the label the local state at $i$ is pure. The three local dephasings commute.

Measure all sites at once in these bases, producing a finite classical law. Every independent triple was a product state by equality in subadditivity and retains entropy $3t$. Every dependent triple retains entropy $2t$ by diagonality and any two elements determine the third. All other points are determined by the distinguished basis since each belongs to a side. Thus the entire classical law has entropy $tR$ on every subset. This proves both directions, including the version prescribing only entries of orders at most three.

\section{Exposure and dimension}
Write $f$ as a sum of two symmetric submodular tables vanishing at the empty set and call either summand $h$. Every tight instance of submodularity, including diminishing returns, and of posimodularity remains tight. Posimodularity follows by applying submodularity after complementing one argument. At each $i$ choose three pairwise disjoint pairs on its long side, avoiding $i$. For any two such pairs $P,Q$, posimodularity of $iP$ and $iQ$ gives $h(i\mid P) + h(i\mid Q) = 0$ by tightness for $f$. Hence each of the three increments is zero.

If $U$ is a set of at most three other points spanning $i$, take one such side pair $P$. The increments of $f$ at $U$, $P$ and their union are zero since their unions with $i$ have size at most six. Tight diminishing returns gives $h(i\mid U) = h(i\mid P) = 0$. Independent sets have additive $h$ by tight subadditivity. Computing the value on a side triangle after deleting each of its points shows that their singleton values agree. This propagates to one common value $b$. For any $X$ orient the cut so $R(X) \le  R(E\setminus X)$. On every subset of $X$ the table equals rank. Start with a basis of $X$ and add the remaining points. All their increments in $h$ vanish by tight diminishing returns from that basis. Hence $h(X) = b f(X)$. Posimodularity with disjoint singletons or subadditivity and symmetry give nonnegative singleton costs. Polyhedrality gives exposure. When realizable, the ray is exposed also in the closed quantum entropy cone by adding total entropy to the sum of the tight submodular slacks. Total entropy zero forces symmetry by Araki–Lieb.

Each side triangle gives a Latin square on finite supports. Any two labels are independent and either input is recovered from the other and the output. For each fixed input the other input is permuted onto the output support, by recoverability and independence. Varying the fixed input sends any fixed symbol through the entire output support, so all probabilities coincide. Connectivity makes every alphabet uniform of a common size $q$ with $t = \log (q)$. The local support dimensions in any quantum realization equal $q$ because the record basis spans the support.

Given any computable bound on $q$ for the multilinear positive instances, enumerate all labellings of all sites as functions on $q^{3}$ equiprobable basis words up to that bound. Check all ranks by counting fibres. The resulting test accepts every multilinear positive instance and rejects every instance without an entropic realization. This contradicts the finite-list reduction. A computable bound on $t$ in bits would also bound $q$.

\section{Four-site tests with disjoint systems}\label{argument:Finite-recognition:statement2}
Use sites $A_{i},B_{i},C_{i}$ for each point $i$ and impose all three vanishing conditional mutual informations within each triple. In addition impose the following tests for each $i$ and each set $J$ of at most two other indices, writing $A_{j}$ collectively as $A(J)$.
\[
I(A_i:A(J)\mid B_i)=0.
\]
By the chain rule these are conjunctions of tests between single sites conditioned on at most two others. For every independent triple $\{i,j,l\}$ impose independence of its $A$ sites by setting $I(A_{i}:A_{j})$ and $I(A_{i}A_{j}:A_{l})$ to zero, again splitting by the chain rule. Require pairwise independence for all distinct $A$ sites. For every three-point circuit $\{i,j,l\}$ and each choice of $i$ in it impose
\[
I(A_i:B_i\mid A_j A_l)=0.
\]
The conclusion is $I(A_{1}:B_{1}) = 0$ for one basis point. A classical entropic realization violates it after triplicating each label. A pure realization for these tests follows by purifying the diagonal state on one extra untested site. For linear laws the purification can use a coherent copy of the independent inputs, giving a stabilizer state.

\section{A common record from two Markov equalities}
If $I(C:A\mid B) = I(C:B\mid A) = 0$, the \href{https://arxiv.org/pdf/quant-ph/0406162}{Linden and Winter decomposition, proof of Theorem 1} gives a register $J$ readable on $A$ and $B$ such that $AB,C$ are product conditional on $J$. Indeed the two Markov decompositions split $A$ and $B$ into local orthogonal sectors. In a joint sector the $C$ state is a product factor depending separately on each sector index, so its value labels a common partition of the indices. If also $I(A:B\mid C) = 0$, then the common register satisfies $H(J\mid C)=0$ by data processing, and $I(A:B\mid J)=0$ by expanding the conditional mutual information in those sectors.

Apply this to $A_{i},B_{i},C_{i}$. More explicitly, conditional on a common label $z$, the state has the form $\rho ^{z}_{AB} \otimes  \rho ^{z}_C$, where $A$ and $B$ each contain orthogonal records of $z$. Expanding entropies gives
\[
0=I(A:B\mid C)=H(z\mid C)+\sum_z p_z I(A:B)_{\rho^z} .
\]
The first term is nonnegative since $z$ is classical. Thus the $AB$ marginal is a mixture of product states $\alpha ^{z} \otimes  \beta ^{z}$ with locally orthogonal sectors at both sites. Its mutual information is exactly the label entropy.

For $O = A(J)$ the condition $I(A_{i}:O\mid B_{i})=0$ gives a channel from $B_{i}$ to $B_{i}O$ recovering the marginal on $A_{i}B_{i}O$ from $A_{i}B_{i}$. This follows directly from the Markov decomposition by preparing the conditional right factor. Applying it to the product mixture just found shows that $A_{i}$ is independent of $B_{i}O$ within each label block. The $B_{i}$ part retains the label because the $A_{i}B_{i}$ marginal is unchanged. Expanding the three block entropies therefore gives
\[
I(A_i:B_i\mid O)=H(Z_i\mid O).
\]
The labels $Z_{i}$ can all be read jointly on the $A$ sites. On any group of up to three $A$ sites their joint state is a mixture of products of the fixed conditional states $\alpha ^{z}$. Indeed for each site the channel argument just given expresses that marginal as a direct sum over its label of $\alpha ^{z}$ times the other sites. Project onto all the labels in the group. Each conditional factor separates from the rest and depends only on its own label. As the sectors are orthogonal, $H(Z_{i}\mid A(J)) = H(Z_i\mid (Z_j)_{j\in J})$.

Thus the classical labels satisfy every prescribed independence and every prescribed three-point determination. On each side triangle, independence of pairs and determination from a pair give equality of singleton entropies by calculating the joint entropy in three ways. All entropies therefore have a common singleton scale, positive when the conclusion fails. The distinguished basis determines all labels. Every independent triple has the full entropy of this basis. This gives a classical entropic realization and proves Theorem~2. It also transfers the absence of computable dimension bounds to witnesses against these implications.

\section{Promise and scope}
On a finite list of inputs run the proposed promise procedure on all members in parallel. Stop on a positive answer or when every answer is negative, reversing the output convention for implication. On a negative list every member lies in the negative class. On a positive list at least one member lies in the multilinear class. This works even if the procedure can diverge outside the two classes. For the finitely many small geometries, hard-code their true entropic status.

\href{https://arxiv.org/pdf/2612.24918}{Chen} proves unconditional classical inequality undecidability, and \href{https://hexagonmath.org/pdf/2612.06922v1}{Barez} gives an unconditional quantum result on pair entropies. The results here concern positive multiples of specified primitive rays and implications between elementary independence constraints. Part~III treats membership in the closed cone by a separate reduction.

\clearpage
\endgroup
\begingroup
\def\theHsection{II.\arabic{section}}
\def\theHmaintheorem{II.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{II.\arabic{figure}}
\def\theHtable{II.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{II.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{II. Exposed stabilizer entropy rays with no quantum realization}{chapterII}
\phantomsection\label{part-Stabilizer-closure}
\markboth{Eren Ercan}{Part II}
\begin{center}
{\scshape Part II}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Exposed stabilizer entropy rays with no quantum realization\end{minipage}
\end{center}

\section{A ray missing at every scale}
For a prime $p$ let $K_{p}$ denote the closed conic hull of the entropy vectors of pure stabilizer states with arbitrarily many $p$-level systems per party. Let $K$ be the closed conic hull over all such primes. Use the same logarithm base on all parties.

\begin{recordtheorem}\label{Stabilizer-closure:statement1}
There is an integer table $f$ with entries from zero to three, all singleton entries one and all pair entries two, such that
\[
f\in\bigcap_{p\ {\rm prime}} K_p,\qquad \{t>0:\ S(\rho)=tf\text{ for some finite-dimensional state }\rho\}=\varnothing .
\]
Its ray is exposed in the closed quantum entropy cone and in the cone of symmetric submodular tables vanishing at the empty set. Even the entropy vector through order three has no positive multiple realized by any finite-dimensional state, including mixed states. Every point of the full ray is a limit of entropy vectors of finite-dimensional pure states.
\end{recordtheorem}

\begin{recordtheorem}\label{Stabilizer-closure:statement2}
For tables of this form promised to have no such finite realization, no algorithm can distinguish membership in every $K_{p}$ from being outside $K$. In fact even a procedure halting affirmatively on the first class and never accepting the second is impossible. The same conclusions hold when the input specifies only one-, two- and three-party entries and the question concerns their projection. Thus membership is undecidable for every fixed prime, including two.
\end{recordtheorem}

Here and below $K$ allows varying prime factors via conic combinations. The result makes no assertion about the larger class defined with general cyclic prime-power Pauli modules. The argument for nonmembership uses linear ranks over fields.

The construction uses the partial Dowling geometries in \href{https://arxiv.org/pdf/2206.03465}{Kühne and Yashfe, Sections 3, 4 and 9}. We give the reduction, including why the same examples work in every characteristic. The first part proves the finite-state rigidity statement independently of any stabilizer assumption.

\section{A rank-three geometry and its cuts}\label{argument:Stabilizer-closure:statement1}
Use three basis points $b_{1},b_{2},b_{3}$. On each oriented side $ij$ in cyclic order $12,23,31$ put a point for each symbol $g$ in a finite list containing the identity $e$ and inverses. The side with its endpoints is a line. A transversal triple labelled $g,h,l$ in cyclic order is a line when the product lhg is prescribed to be the identity. Use the inverse and identity relations throughout. Require that two different prescribed triples never share two points. These are the simple rank-three geometries of the first part. The construction works directly by taking all remaining lines to be pairs. The rank is one on points and two on sets of at least two points lying in one line. All other nonempty sets have rank three.

Take at least $30$ symbols, so that any bounded group of sites used below leaves a spanning complement. Every partition has a spanning side because two lines cannot cover the three long sides. Write
\[
f(X)=\min\{R(X),R(E\setminus X)\}=R(X)+R(E\setminus X)-3 .
\]
The proof of Theorem~1 in Part~I shows that $f$ is exposed in the symmetric submodular cone. It proves that any finite realization of the entries through order three at positive scale gives a finite joint law realizing the same multiple of $R$. Each symbol occurs in a transversal triple by the inverse relations. In particular the two lines used at each point are distinct, as required by that proof.

\section{Recovering linear ranks from stabilizer entropies}
A pure prime stabilizer with Lagrangian label space $L$ and local system counts $d_{i}$ gives subspaces $U_{i}$ of the dual $L^*$ by restricting to $L$ the coordinate functionals on site $i$. Write $U(X)$ for their sum. In base-$p$ units the entropy satisfies
\[
\dim U(X)=s(X)+\sum_{i\in X}d_i,\qquad \dim(U(X)\cap U(Y))=I_s(X:Y)\quad(X\cap Y=\varnothing).
\]
Indeed the projection of $L$ to $X$ has kernel the labels supported on the complement, so the identity follows from purity and the stabilizer trace formula. Indeed the partial trace of the normalized stabilizer projector retains just the labels supported on the measured set. The retained projector has rank equal to the local dimension divided by the number of those labels. The same formula for subsystems holds by retaining the purification in the calculation.

Suppose conic sums of these entropy tables converge through order three to $R$. The arguments below use dimensions summed with precisely the nonnegative coefficients of those sums, absorbing any change of entropy units. All subspace operations are performed separately in each summand. Full tables have bounded coordinates by subadditivity. Pass to a convergent subsequence with limit $h$. It obeys strong subadditivity and weak monotonicity.

Choose four disjoint triples $D_{1},\ldots ,D_{4}$, each formed by two internal points of side $12$ and one internal point of side $23$. Each has rank three. Starting from any one of them, insert $b_{1},b_{2}$ using side $12$ and then $b_{3}$ using side $23$. Now any point can be inserted using two basis points. Every insertion of $j$ has entropy increment at most zero by strong subadditivity and the values on collinear triples. As long as the set has size at most $16$ each increment is at least zero by weak monotonicity, conditioning on two fresh points of the long side through $j$. The same lower bound permits deleting any intermediate insertions. Thus $h$ equals three on every set of size at most $12$ containing one of these triples.

For each $i$ choose a triple $D$ not containing it and in each summand set $W_{i} = U_{i} \cap  U(D)$. Its weighted dimension tends to one. For any other chosen triple $D'$ avoiding $i$, $W_{i}$ lies in $U(D')$ up to weighted codimension tending to zero. Indeed
\[
\dim W_i-\dim(W_i\cap U(D'))\le I_s(i:DD')-I_s(i:D'),
\]
since the two intersections with $U_{i}$ lie in $U_{i} \cap  U(DD')$. Both terms on the right tend after weighting to one. For $D' = D$ the loss is zero.

For a set $X$ of at most three sites take a chosen triple $D'$ disjoint from $X$. The sum $W(X)$ lies in $U(X)$, and outside $U(D')$ it loses at most the sum of the individual codimensions. Its limiting upper dimension is at most $I_{h}(X:D') = R(X)$. For the lower bound the dependencies between the $W_{i}$ are a subspace of the dependencies between the $U_{i}$, giving
\[
\dim W(X)\ge\sum_{i\in X}\dim W_i-\left(\sum_{i\in X}s(i)-s(X)\right).
\]
The lower limit is $R(X)$. The entire sum also lies up to vanishing codimension in each of $U(D_{1})$ and $U(D_{2})$. A point in one chosen triple may use that same triple here because $U_{i}$ is already contained in its span. The intersection has limiting dimension three. Taking bases of individual subsets now proves convergence of the full weighted rank tables to $R$.

Since $R$ is a connected matroid rank it spans an extreme ray in the polymatroid cone. Indeed the tight monotonicity equalities force every summand to be determined by its values on independent sets. Tight subadditivity on such sets and comparison of deletions from each circuit force a common singleton value. Normalize each nonzero rank table at its full set. These normalized tables lie in a compact polytope and the target divided by three is a vertex. A linear functional exposing this vertex shows that one can choose a sequence of single arrangements converging after normalization to $R/3$. Consequently there are individual arrangements with all ranks, divided by a common integer block size $c$, tending to $R$. Take $c$ to be the nearest positive integer to a third of total dimension, or just the dimension at $b_{1}$. We permit the characteristics to vary.

Conversely a sequence of such arrangements over the prime field gives $f$ in $K_{p}$. Evaluate a basis of each subspace on a uniform vector in the dual ambient space. Take the uniform pure state on the image code. Its entropy at $X$ is the rank on $X$ plus the rank on the complement minus the full rank. To see this, quotient the code by the sum of the two subcodes supported on the individual sides. Each coset gives a product of uniform vectors on cosets on the two sides. Distinct cosets have disjoint supports on both sides. This proves the entropy formula with a flat spectrum. Division by $c$ and passage to the limit give $f$.

\section{The group detected by the ranks}
Fix a finite presentation. We recover its relations from rank estimates with errors $o(c)$. Replace all individual subspaces by spaces of dimension $c$ by deletions or extensions of dimension $o(c)$. This changes every rank by $o(c)$. The basis spaces are independent up to $o(c)$ dimensions. Trim them to an independent sum and add fresh directions to restore their dimensions. Project every other space into the basis sum along a complement. Its dimension loss is $o(c)$ by the ranks with the basis.

A side space on $ij$ can be projected into the sum of the ith and jth blocks with loss $o(c)$, since its span with those two blocks has dimension $2c+o(c)$. Its projections onto each of these blocks have rank $c-o(c)$ by independence of each pair. On a subspace of codimension $o(c)$ both projections are injective. Extend the resulting partial isomorphism to an invertible map. Thus, up to changing $o(c)$ dimensions, the space is a graph of the form
\[
\{(x,-A_{ij}(g)x):x\in F^c\}
\]
in the indicated blocks. Distinct symbols on a side give differences of rank $c-o(c)$. For a transversal line the rank of the three graphs is $2c$ plus the rank of
\[
I-A_{31}(l)A_{23}(h)A_{12}(g).
\]
This follows by solving for cancellation in the three coordinate blocks. Hence the product equals the identity up to rank $o(c)$. Change coordinates successively to put the first two identity maps equal to $I$. The third equals $I$ up to rank $o(c)$ by the identity triple. The cyclic triples for inverses then identify the three matrices for each symbol up to rank $o(c)$, since adjacent occurrences of inverse symbols multiply to $I$ in any cyclic position. Call one choice $A(g)$.

A fixed consequence of the relators has product equal to $I$ up to rank $o(c)$. This follows by writing it as a finite product of conjugated relators and their inverses. Rank distance is bi-invariant on invertible matrices and subadditive along products. Thus if a marked symbol remains different from $e$ in the list, its nontriviality in the presented group is necessary. Otherwise its matrix differs from identity by rank both $o(c)$ and $c-o(c)$. This also proves the converse for any quotients of the generator list preserving the distinction of the marked symbol.

In the exact classical case the same conclusion holds in a finite quotient. One can invoke \href{https://arxiv.org/pdf/2206.03465}{Kühne and Yashfe, Theorems 4.5 and 4.6}, or argue as follows. Fix a word of positive probability in the label distribution. Holding each side symbol at its value on this word gives a bijection of the input alphabets at the ends of the side by the Latin square property. Around every transversal line the three bijections compose to the identity. Indeed the independent basis inputs let the first vary arbitrarily and the next two be chosen by the first two bijections. The third side symbol is determined by the first two, so it has its fixed value too. Different symbols on one side give distinct bijections since those symbols form an independent pair and determine the two endpoints by rank. Normalize the identity bijections as in the matrix argument. This gives a finite permutation representation separating the marked symbol from the identity.

\section{One sequence of approximate models for every characteristic}
Take a finitely presented torsion-free sofic group and a finite list of distinct elements including inverses and the identity. Prescribe all triples with product identity. A sofic approximation gives permutations whose products agree on a fraction tending to one with the indicated products of group elements, and nonidentity elements have fixed fraction tending to zero. Use increasing finite sets containing every fixed power of every needed product and difference in the limit.

If a fixed word represents a nonidentity element, its first $M$ positive powers are nonidentity for any fixed $M$. The fraction of letters in cycles of length at most $M$ for the word permutation is at most the sum of the fixed fractions of these powers, hence tends to zero. The remaining cycles number at most the degree divided by $M$. Let $M$ increase. For every field the kernel dimension of $I$ minus a permutation matrix is exactly its number of cycles, by constancy on cycles. Thus the normalized rank of that difference tends to one. For identity words it tends to zero by the fraction moved.

Use the same permutations on the three sides in the graph construction above, with $c$ the permutation degree. The rank computations show that every triple on one side has rank $2c$ after including at least two distinct points, up to $o(c)$, and transversal triples have precisely the prescribed limiting ranks. For triples using two distinct points on a side, those span that pair of coordinate blocks up to $o(c)$. A third point outside the side projects onto the remaining block. A basis point together with two internal points of different sides gives full rank by eliminating the two other coordinate blocks, starting at an end of the path of two sides away from the basis point. The three basis points themselves are independent. Pairs have the indicated ranks directly. All larger sets either lie on a line or contain a basis. This verifies the simultaneous realization over all prime fields.

\section{Undecidability under the promise of impossibility at finite scale}\label{argument:Stabilizer-closure:statement2}
Choose a finitely presented torsion-free sofic group $G$ with undecidable word problem, as in \href{https://arxiv.org/pdf/2206.03465}{Kühne and Yashfe, Theorem 2.11}. In the Baumslag–Solitar group with relation $t a^{2} t^{-1} = a^{3}$, take $z$ to be the commutator of $a$ with $tat^{-1}$. This element is nonidentity by Britton’s lemma, since expanding the commutator gives a reduced word. In any finite quotient the orders of $a^{2}$ and $a^{3}$ coincide. Thus the order of the image of $a$ is coprime to six and $t$ normalizes its cyclic subgroup. Every such quotient kills $z$.

The Baumslag–Solitar group is torsion-free by the HNN normal form, since a finite-order element is conjugate into the infinite cyclic base. It is sofic by \href{https://www.uni-muenster.de/FB10/mjm/vol_4/mjm_vol_4_06.pdf}{Collins and Dykema, Corollary 3.6}. Its free product with $G$ is torsion-free by normal form and sofic by their Theorem $3.4$. For a word $w$ in $G$ mark the commutator of $w$ with $z$ in this free product. It is nontrivial exactly when $w$ is nontrivial, and is trivial in every finite quotient.

Make a finite symmetric triangular presentation with this marked word as a generator, naming intermediate products, adding a symbol for the identity, inverse symbols and the corresponding relations. Include at least thirty distinct powers of $a$ in the list by naming them. Enumerate all partitions of the symbol list keeping these powers distinct and the marked symbol separate from the identity, respecting inverses. For each, enumerate all possible consistent sets of transversal triples containing the prescribed relations and closed under cyclic order as dictated by the relations. Discard violations of uniqueness for the completion of a pair, or of the identity and inverse rules. This is a finite calculation. When the marked word is nontrivial, the actual equalities and actual products in the group give one member of this list.

No listed table has a positive finite quantum realization, even locally, because the classical consequence would separate the marked word in a finite quotient. If $w$ is trivial, no table can be in $K$, even locally, by the approximate matrix argument. If $w$ is nontrivial, at least one table belongs to every $K_{p}$ by the permutation construction. Choosing any nontrivial $w$ proves existence. One can also omit $G$ and use the marked word $z$ alone for that assertion. The list reduction shows that a procedure accepting every positive instance and no negative one would semidecide nontriviality by running on the list in parallel. Triviality is already semidecidable by enumerating proofs from the relators. This contradicts the choice of $G$.

\section{Consequences for the closed quantum cone}
If $f$ belongs to $K_{p}$, scaled stabilizer vectors converge to $f$, taking tensor products and rational approximation for any finite conic sums. To obtain $tf$ as an unscaled limit for $t > 0$ take enough additional copies at each stage that their entropy tables divided by $L$ tend to $f$ with $L$ tending to infinity. Embed the vector in local spaces with one extra orthogonal symbol at each site. Superpose it with the all-extra-symbol product vector, with squared weights $t/L$ and $1-t/L$. Each nontrivial marginal is a direct sum. Its entropy is the rescaled entropy plus the binary mixing entropy, which tends to zero. The full vector is pure. Thus the ray lies in the closed quantum cone. Every sequence of finite states approaching a positive point requires unbounded maximum local dimension, by compactness at each bounded dimension.

The same tight symmetric submodular equalities expose the ray throughout the closed quantum cone after adding total entropy. For precision, write the exposer using only submodular slacks, with each tight posimodular slack replaced by its complement form. Total entropy zero enforces symmetry by Araki–Lieb. Consequently the conic hull of finite quantum entropy vectors misses the entire positive ray as well, since every summand of an exposed point must lie in the same face.

\href{https://arxiv.org/pdf/2306.00199}{Christandl, Durhuus and Wolff} establish nonclosedness near the origin. The present construction gives an exposed ray with no positive finite point at any scale. The group reduction here distinguishes closed stabilizer cones. Nonmembership in the unrestricted closed quantum cone does not follow from the linear-rank argument.

\begin{research}\label{question-1}
Can a primitive exposed integer ray in every closed prime stabilizer cone fail to have a finite quantum realization at every positive scale when all singleton entropies are one and only the pair coordinates are prescribed? Here exposure is required in the projected cone.
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{III.\arabic{section}}
\def\theHmaintheorem{III.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{III.\arabic{figure}}
\def\theHtable{III.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{III.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{III. Undecidability of membership in the closed quantum entropy cone}{chapterIII}
\phantomsection\label{part-Quantum-recognition}
\markboth{Eren Ercan}{Part III}
\begin{center}
{\scshape Part III}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Undecidability of membership in the closed quantum entropy cone\end{minipage}
\end{center}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\KK}{\mathcal K}
\newcommand{\PP}{\mathcal P}
\newcommand{\BB}{\mathcal B}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\FF}{\mathbb F}
\newcommand{\cond}{\mid}
\newcommand{\cst}[1]{[\,#1\,]}

\section{Membership in the closed quantum cone}\label{Quantum-recognition:sec:intro}

Suppose that for every nonempty subset of a finite set of parties we are given a nonnegative integer. Can finite quantum systems have joint entropies arbitrarily close to those numbers, all at once? We prove that even the affirmative answers cannot be enumerated. This holds on a family where the numbers are at most six and every positive scale fails to be attained. In fact one can discard all observations except four joint entropies per party, with each observation shared by its two parties.

Write $S(A)$ for the von Neumann entropy in bits of the marginal on $A$, and set $S(\varnothing)=0$. Let $\QQ_T$ be the closure of the entropy tables of finite-dimensional states on parties $T$. We allow mixed states and arbitrary finite local dimensions. Let $\KK_T(p)$ be the closed conic hull of the tables of pure stabilizer states with any number of $p$-level systems grouped at each party, where $p$ is prime. Thus
\[
                 \bigcap_p\KK_T(p)\ \subseteq\ \QQ_T .
\]
Indeed tensor products add tables, and a mixture of a tensor power and a locally orthogonal product flag realizes any scaling in the limit. For pure tables one can instead use a coherent superposition, as in Section~\ref{Quantum-recognition:sec:sofic}.

\begin{maintheorem}\label{Quantum-recognition:th:full}
There is no algorithm accepting all inputs in $\bigcap_p\KK_T(p)$ and accepting none outside $\QQ_T$, even under the following simultaneous promises.
\begin{enumerate}
\item The input has entries in $\{0,\ldots,6\}$, all singleton entries are one, and it spans an exposed ray of the cone of symmetric submodular functions vanishing at $\varnothing$.
\item No positive multiple is the table of a finite-dimensional state.
\end{enumerate}
The distinction remains impossible given only the entries through order six. In the negative case these have no completion in $\QQ_T$. In either case no positive multiple of the partial table has a finite realization.
\end{maintheorem}

For a graph $G=(T,E)$ write $p_G(S)=(S(ij))_{ij\in E}$, with juxtaposition denoting union. Write $\BB_T$ for the polyhedral cone of nonnegative tables vanishing at $\varnothing$ that satisfy submodularity, Araki--Lieb and weak monotonicity. The last inequality reads $S(A\mid B)+S(A\mid C)\ge0$ for disjoint $A,B,C$, where $S(A\mid B)=S(AB)-S(B)$.

\begin{maintheorem}\label{Quantum-recognition:th:pair}
Membership in $p_G(\QQ_T)$ is not semidecidable for either of the following classes of graphs.
\begin{enumerate}
\item All complete graphs.
\item Connected simple $4$-regular bipartite graphs of girth at least $c\log |T|$, for an absolute $c>0$.
\end{enumerate}
One may restrict to entries in $\{0,\ldots,6\}$ on an exposed ray of $p_G(\BB_T)$ with no finite realization at any positive scale. Even the following promise problem admits no affirmative semidecision. Accept if the data are limits both of diagonal states and, for each prime separately, of scaled pure stabilizer tables on $T$. Never accept if even a limit of quantum observations is impossible.
\end{maintheorem}

Here semidecision means halting with acceptance on every affirmative input, with rejection or divergence allowed on negative inputs. The party count varies. At maximum degree three Barez \cite[Proposition 2.1]{Barez} gives an explicit finite generating set of attainable vectors, so linear programming decides membership. Single-site observations alone permit every nonnegative tuple by taking product states.

\begin{center}\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Closed cone & Theorem~\ref{Quantum-recognition:th:full}, Sections~\ref{Quantum-recognition:sec:group}--\ref{Quantum-recognition:sec:end}. A conditional rank detects a word on a single path.\\
Prescribed pairs & Theorem~\ref{Quantum-recognition:th:pair}, Section~\ref{Quantum-recognition:sec:pairs}. A cycle of copies preserves exposure at degree four.\\
Every prime & Proposition~\ref{Quantum-recognition:prop:positive}. Cycle counts give a common integer limit.\\
Every finite scale & Proposition~\ref{Quantum-recognition:prop:finite}. A finite state would separate a marked element in a finite quotient.\\
Path extension & Lemma~\ref{Quantum-recognition:lem:path} and Appendix~\ref{Quantum-recognition:sec:appendix}. A repeated table gives independent site blocks.\\
\bottomrule
\end{tabularx}
\end{center}

\subsection*{Related results}
Yashfe \cite{Y} proves undecidability for the closure of the classical entropy region. K\"uhne and Yashfe \cite{KY} encode group presentations by matroids. Chen \cite{Chen} proves universality for linear images of entropy and rank cones. Barez \cite[Theorem 3]{Barez} realizes enumerable generators by linear images of pair data on a fixed graph of maximum degree four. In that theorem the linear map carries the input. Theorems~\ref{Quantum-recognition:th:full} and~\ref{Quantum-recognition:th:pair} prescribe every observed coordinate and allow the ground set to vary. They apply to points with no realization anywhere on their open ray. For nonclosedness near the origin see Christandl, Durhuus and Wolff \cite{CDW}.

The quantum input to the argument is the zero-defect case of the path extension of Barez \cite[Lemma 4.1]{Barez}. We give a proof in the appendix, using the tests of \cite{Barez,BFF}. Figure~\ref{Quantum-recognition:fig:exchange} illustrates how a third coordinate at one site turns a relation into a reversible change of observations. Reversibility on the whole path is what permits a decision problem about a single table.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex, every node/.style={font=\small},
old/.style={->,line width=1pt,MidnightBlue},new/.style={->,densely dashed,line width=1pt,BrickRed},
pt/.style={circle,inner sep=1.7pt,fill=black}]
\coordinate (l) at (0,0); \coordinate (r) at (7.4,0);
\coordinate (x) at (3.7,1.25); \coordinate (y) at (3.7,-1.25);
\draw[old] (l)--node[above,sloped]{$g$}(x);
\draw[old] (x)--node[above,sloped]{$h$}(r);
\draw[new] (l)--node[below,sloped]{$g'=bg$}(y);
\draw[new] (y)--node[below,sloped]{$h'=hb^{-1}$}(r);
\draw[->,thick] (x)--node[midway,right,fill=white,inner sep=2pt]{$C$}node[midway,left]{$b$}(y);
\foreach \v/\pos/\lab in {l/left/X_{i-1},r/right/X_{i+1},x/above/X_i,y/below/Y_i}
\node[pt,label=\pos:{$\lab$}] at (\v) {};
\draw[gray!65] (9,-1.45)--(9,1.45);
\node[align=left,anchor=west] at (9.25,0) {Given $C$, both paths\\determine each other.\\[6pt]
Before the swap\\$Y_i$ is unused.\\[4pt]After the swap\\$X_i$ is unused.};
\end{tikzpicture}
\caption{An arrow $u\overset{g}{\longrightarrow}v$ records $v-gu$ in the linear model. Each triangle permits exchange of its two sloping edges once $C$ is given. The unused coordinate makes $C$ independent of the observations together with the target, first above and then below. The proof needs only these rank identities.}\label{Quantum-recognition:fig:exchange}
\end{figure}

\section{A presentation and a finite list of tables}\label{Quantum-recognition:sec:group}
Fix a finitely presented torsion-free sofic group $G_0$ with undecidable word problem \cite[Theorem 2.11]{KY}. Given a word $w$ in its generators put
\[
   G=G_0 * \langle a,t\mid ta^2t^{-1}=a^3\rangle,\qquad
   z=[a,tat^{-1}],\qquad s=[w,z],
\]
where $[u,v]=uvu^{-1}v^{-1}$. This group is torsion-free by the normal forms for HNN extensions and free products. It is sofic by Collins and Dykema \cite[Theorem 3.4 and Corollary 3.6]{CD}. Indeed the associated subgroups of the infinite cyclic group are cyclic.

Britton's lemma gives $z\ne1$, since each intervening power of $a$ in the expanded commutator has exponent $\pm1$. In a finite image the square and cube of $a$ have the same order. Thus the order of $a$ is coprime to six and $t$ normalizes the cyclic subgroup generated by $a$. In particular $z$ dies in every finite quotient. Free product normal form gives
\begin{equation}\label{Quantum-recognition:eq:mark}
 s\ne1\quad\Longleftrightarrow\quad w\ne1,\qquad
 s\text{ dies in every finite quotient of }G .
\end{equation}

Use a finite alphabet with a letter $e$ for the identity, a letter for $s$, and formal inverses. Name partial products to present all defining relations by equations $hg=l$, including both identity and inverse equations. This is a monoid presentation of the group since each generator has a two-sided inverse. In chronological order $g,h$ has product $hg$. Equality of words admits a finite derivation by using the equations in either direction in context and inserting or deleting $e$.

\subsection{Six coordinates}
A packet consists of two sites of types $0,1$. At site $i$ take three coordinates $X_i,Y_i,Z_i$. In addition to these six labels, take a label $D(u,v,g)$ for every ordered pair of distinct coordinates and each letter. The intended linear observation is $v-gu$. Let $V$ denote all labels. Write $U_i$ for the coordinates of type $i$ and all labels having both endpoints there. Write $E$ for the remaining labels.

Enumerate every matroid rank $R$ on $V$ with singleton ranks one, values at most six and six independent coordinates. This is a finite computation using monotonicity, integrality and submodularity. Say that $A$ determines $B$ if $R(B\mid A)=0$. Keep precisely the ranks passing the following tests.
\begin{enumerate}
\item For $D=D(u,v,g)$ the triple $u,v,D$ has rank two and each pair has rank two. The labels $D(u,v,g)$ and $D(v,u,g^{-1})$ determine each other.
\item The coordinates and the edges labelled $e$ have the graphic rank of $K_7$, with each coordinate represented by its edge to the seventh vertex and opposite orientations parallel.
\item For every equation $hg=l$ and distinct $u,v,b$ the triple
\[
 D(u,v,g),\quad D(v,b,h),\quad D(u,b,l)
\]
has rank two, as does each pair in it.
\item With $J_i=D(X_i,Z_i,e)$ require
\begin{equation}\label{Quantum-recognition:eq:marked}
 R(J_0,J_1,D(X_0,X_1,s),D(Z_0,Z_1,e))=4 .
\end{equation}
Also require $R(D(u,v,s),D(u,v,e))=2$ for every $u\ne v$.
\end{enumerate}
In particular $R(U_0)=R(U_1)=3$ and $R(U_0U_1)=6$. The matroid is connected, since each edge label belongs to a circuit with its two coordinates.

\subsection{From ranks to symmetric tables}
Take $M=100(2^{|V|}+|V|+1)+6$ copies of every label. For a subset of the resulting party set $T$ write $\pi A$ for the labels present. Put
\begin{equation}\label{Quantum-recognition:eq:table}
 f(A)=\min\{R(\pi A),R(\pi A^c)\}=R(\pi A)+R(\pi A^c)-6 .
\end{equation}
Indeed choose one copy of every edge of $K_7$. Colour them by their shore. If one colour is disconnected, the other contains every edge between its components and hence is connected. One shore therefore has full rank. The second expression proves symmetric submodularity. On a set omitting one copy of each label, every subset has value equal to the rank of its labels.

\section{A common limit over all prime fields}\label{Quantum-recognition:sec:sofic}
\begin{proposition}\label{Quantum-recognition:prop:positive}
If $s\ne1$, some retained $R$ gives $f\in\bigcap_p\KK_T(p)$. The same sequence of permutations works over all fields.
\end{proposition}
\begin{proof}\label{argument:Quantum-recognition:prop:positive}
Soficity gives permutations on $c$ points approximating multiplication in normalized Hamming distance with errors tending to zero on each fixed finite set. Take increasing sets exhausting $G$. The fixed fraction tends to zero for every nonidentity element. For any fixed word with product $u$, let $P$ be the product of its assigned permutation matrices. Then in every characteristic
\begin{equation}\label{Quantum-recognition:eq:cycles}
            c^{-1}\rk(I-P)\longrightarrow {\bf1}_{u\ne1}.
\end{equation}
For $u=1$ only $o(c)$ points move. Otherwise every fixed positive power is nonidentity by torsion-freeness. The fraction of points on cycles of length at most $b$ is bounded by the sum of the fixed fractions for the first $b$ powers. Longer cycles number at most $c/b$. The kernel dimension is the number of cycles. Let $c$ and then $b$ tend to infinity.

Take six independent input vectors in $\FF_p^c$ and all observations $v-P_g u$. For each subset of labels compute the kernel of the joint map. Propagate $v=P_g u$ on a spanning tree of each edge component, allowing isolated vertices. A coordinate constrained to zero kills its component. Otherwise a free root vector is subject to the cycle equations. If all cycle words are trivial, the sum of their codimensions is $o(c)$. If one is nontrivial, the remaining dimension is $o(c)$ by \eqref{Quantum-recognition:eq:cycles}. The normalized joint ranks thus converge to a common integer rank table $R$. Submodularity passes to the limit. The edge and triangle tests follow from the identity words, the graphic test from the identity subgraph, and the marked tests from the two cycles with product $s$ or its inverse.

Repeat each output $M$ times and let $L$ be the image code. The equal superposition over $L$ is a pure stabilizer state, stabilized by translations by $L$ and phases from its annihilator. For any shore $A$ its entropy in units of $\log_2 p$ is
\[
        \dim L|_A+\dim L|_{A^c}-\dim L .
\]
Indeed quotient by the sum of the two subcodes supported on opposite shores. Each coset gives a product of uniform vectors, with orthogonal factors on each side across different cosets. All Schmidt weights are equal. Dividing by $c$ gives \eqref{Quantum-recognition:eq:table} in the limit.

For an unscaled sequence approaching $t f$, superpose the code state with a product vector locally orthogonal at every site. Give the code state squared amplitude $t/(c\log_2 p)$ for large $c$. Each proper nonempty shore acquires just the binary entropy of that weight in addition to the scaled entropy. This extra term tends to zero and the total state stays pure.
\end{proof}

\section{One path for a word derivation}\label{Quantum-recognition:sec:path}
A polymatroid is a monotone submodular function vanishing at $\varnothing$. In such a function determination persists after any further conditioning, by diminishing returns. Thus two collections determining each other can be substituted in any larger collection.

\begin{lemma}[Path extension with repeated labels]\label{Quantum-recognition:lem:path}
Let $V=U_0\sqcup U_1\sqcup E$ and let $h$ be a polymatroid with singleton ranks one and $h(U_0U_1)=h(U_0)+h(U_1)$. Suppose the repeated table $A\mapsto h(\pi A)$ on $100(2^{|V|}+|V|+1)$ copies per label belongs to the closed quantum entropy cone. On any finite path with alternating site blocks $U_0,U_1$ and one copy of $E$ per edge there is a polymatroid $H$ whose restriction to each edge and its two sites is $h$, with all site blocks jointly independent.
\end{lemma}

This is the limiting case of \cite[Lemma 4.1]{Barez} where repetitions have zero defect, the two sites are independent and the full conditional increments vanish. Appendix~\ref{Quantum-recognition:sec:appendix} gives a direct proof. It is essential that all replacements below use the same $H$.

\begin{lemma}\label{Quantum-recognition:lem:force}
If the entries of $f$ through order six are limits of quantum data, the repeated table of $R$ on $M-3$ copies per label belongs to the closed quantum cone. For a finite realization at scale $t>0$ the corresponding restricted table is $tR(\pi\,\cdot\,)$.
\end{lemma}
\begin{proof}\label{argument:Quantum-recognition:lem:force}
Bounded singletons give a convergent subsequence of full tables by subadditivity. Discard three copies per label. For any retained party $i$ and conditioning set $B$ of other retained parties, use a discarded copy $i'$ and weak monotonicity to get
\[
                     S(i\mid B)\ge -S(i\mid i')=0 .
\]
The restriction is a polymatroid. Repeated labels determine one another. After dividing by the scale, sets through size six have rank $R$. Every edge is determined by two coordinates, so total rank is at most six. For a set of rank $j<6$ in $R$ take a basis of size $j$. Every further member adds zero by the data through size $j+1$, hence all add zero together. A basis of rank six attains the total upper bound. This proves both assertions.
\end{proof}

\begin{proposition}\label{Quantum-recognition:prop:word}
If the entries through order six are limits of quantum data, then $s\ne1$.
\end{proposition}
\begin{proof}\label{argument:Quantum-recognition:prop:word}
Use Lemmas~\ref{Quantum-recognition:lem:force} and~\ref{Quantum-recognition:lem:path} on a path of length $n$ starting at type zero. Index sites by position. The $3(n+1)$ coordinates are jointly independent. Each edge is determined by its two coordinates, in either direction of traversal. For a chronological word $g_1,\ldots,g_n$ define
\[
 P_i=D(X_{i-1},X_i,g_i),\quad Q_i=D(Z_{i-1},Z_i,e),\quad J_i=D(X_i,Z_i,e),
\]
and consider
\begin{equation}\label{Quantum-recognition:eq:F}
 F(g_1,\ldots,g_n)=H(J_n\mid J_0,P_1,Q_1,\ldots,P_n,Q_n).
\end{equation}
On an identity step either adjacent $J$ determines the other given $P_i,Q_i$, by the graphic test on a square. Also $P_i,Q_i$ jointly have rank two conditional on the entire coordinate past. They recover the fresh independent $X_i,Z_i$ given that past, and rank two is the subadditive upper bound. They are therefore independent of all preceding observations and the preceding $J$. By the chain rule appending an identity step preserves $F$. Equation~\eqref{Quantum-recognition:eq:marked} now gives
\begin{equation}\label{Quantum-recognition:eq:contrast}
                   F(e,\ldots,e)=0,\qquad F(s,e,\ldots,e)=1 .
\end{equation}

Consider successive letters $g,h$ and prescribed equations $bg=g'$, $h'b=h$. At the intervening site $i$ adjoin $C=D(X_i,Y_i,b)$ to the conditioning in \eqref{Quantum-recognition:eq:F}. All observations and both end labels together depend only on $X,Z$. Given all those coordinates, $C$ recovers the independent $Y_i$ from $X_i$. Thus $C$ has its full rank one even given the joint list, and adjoining it leaves $F$ unchanged.

By the two triangle tests in Figure~\ref{Quantum-recognition:fig:exchange}, given $C$ the affected observations can be exchanged reversibly for
\[
                D(X_{i-1},Y_i,g'),\qquad D(Y_i,X_{i+1},h').
\]
The modified observations and both end labels now omit $X_i$. Given the other coordinates, $C$ recovers $X_i$ from $Y_i$, so it can be removed. Repeat with the middle coordinates interchanged and the connecting letter $e$. This returns to $X_i$ with letters $g',h'$ and the same $F$.

For $hg=l$ take $b=h$, $g'=l$, $h'=e$. This changes $g,h$ to $l,e$. The identity relations also allow a blank $e$ to slide past any letter. If $s=e$ in $G$, fix a finite derivation, choose $n$ larger than every word length in it and pad with blanks. Each step preserves $F$, contradicting \eqref{Quantum-recognition:eq:contrast}.
\end{proof}

\section{Finite states and exposure}\label{Quantum-recognition:sec:end}
\begin{proposition}\label{Quantum-recognition:prop:finite}
No positive multiple of any retained table through order six has a finite quantum realization.
\end{proposition}
\begin{proof}\label{argument:Quantum-recognition:prop:finite}
Suppose a finite state realizes the data at scale $t>0$. By Lemma~\ref{Quantum-recognition:lem:force} choose three copies of each label. For a triple $A,B,C$ all seven nonempty entropies equal $t$. Thus $I(A:C\mid B)=0$. The structure theorem of Hayden, Jozsa, Petz and Winter \cite[Theorem 6]{HJPW} splits $B$ into orthogonal sectors $J$, with a tensor product across $AB_L$ and $B_RC$ in each sector. The $AC$ marginal is a mixture of product states, so
\[
 t=I(A:C)\le\min\{I(A:J),I(C:J)\}\le H(J)\le S(B)=t .
\]
Equality forces the conditional $B$ states to be pure, and the same holds for $A,C$ since their entropies equal their mutual informations with $J$. At either end the mixture has entropy $H(J)$, so its pure states are orthogonal. Indeed the weighted Gram matrix has the same nonzero spectrum as the mixture, and dephasing it increases entropy strictly unless it is diagonal.

Each triple is therefore supported on the span of orthogonal products $|j\rangle_A|j\rangle_B|j\rangle_C$ in suitable local bases. The total state is supported on the tensor product of these subspaces, by positivity. Tracing out two members of each triple removes every off-diagonal term. We obtain finite classical random variables with joint entropies $tR$.

Fix one joint outcome of positive probability. For every $u,v,g$ fix the observation $D(u,v,g)$ at its value in this outcome. It defines a bijection $\varphi^g_{uv}$ from the support of $u$ to that of $v$. Indeed the three variables are pairwise independent and any two determine the third. For distinct $u,v,b$ and $hg=l$ we have
\[
                   \varphi^h_{vb}\varphi^g_{uv}=\varphi^l_{ub}.
\]
To see this, vary the first coordinate freely and set the next two by the two bijections. Each resulting triple has positive probability since the coordinates are independent. The two observations force their fixed third observation by the triangle test.

Identify all supports by the identity bijections, consistently by the identity triangles and the reversed edges. Triangles with one identity step let either endpoint of any $g$-edge change while the other stays fixed. Ordered pairs of distinct coordinates are connected by these moves. Thus each $g$ gives a single permutation and the equations define a homomorphism of $G$ into a finite symmetric group. The permutation for $s$ differs from the identity. Otherwise the two fixed values of $D(u,v,s)$ and $D(u,v,e)$ would allow every first input, whereas their joint rank two and dependence on $u,v$ force both inputs. There are at least two first inputs since $t>0$. This contradicts \eqref{Quantum-recognition:eq:mark}.
\end{proof}

\begin{lemma}\label{Quantum-recognition:lem:expose}
Each $f$ in \eqref{Quantum-recognition:eq:table} spans an exposed ray of the symmetric submodular cone. If $f\in\QQ_T$ the ray is also exposed there.
\end{lemma}
\begin{proof}\label{argument:Quantum-recognition:lem:expose}
Let $h$ be a summand in a decomposition into two symmetric submodular functions vanishing at $\varnothing$. Each tight submodular inequality stays tight in both summands, as does posimodularity
\[
 h(A)+h(B)\ge h(A\setminus B)+h(B\setminus A),
\]
obtained by complementing one set. For three copies $i,j,l$ of a label, tight diminishing returns gives $h(i\mid j)=h(i\mid jl)=h(i\mid l)$. Tight posimodularity on $ij,il$ makes their two outer increments sum to zero. Thus they vanish and singleton weights agree within a label.

Select one representative per label. Posimodularity on $Ai$ and $ii'$ with a spare copy $i'$ shows $h(i\mid A)\ge0$. The restriction is a polymatroid summand of $R$. Independent sets have additive weights by tight subadditivity. In a circuit every single deletion preserves rank and hence the summand, by tight monotonicity. Comparing deletions equates all weights on that circuit. Connectivity gives one common weight, independent of the selection, and deletion down to bases gives proportionality to $R$.

Orient a shore $A$ so $R(\pi A)\le R(\pi A^c)$. If it contains at least two copies of a label and another lies outside, use tight posimodularity on $A$ and the pair of an inside and an outside copy. Removing the inside copy preserves $h(A)$. If all copies lie inside, submodularity on $A\setminus i,A\setminus j$ is tight for two different copies since a third remains. It determines $h(A)$ from three smaller sets. Each deletion preserves the chosen orientation. Induction proves proportionality on all shores.

The cone is polyhedral, so the extreme ray is exposed. In $\QQ_T$ the zero-total-entropy face is symmetric by Araki--Lieb. Adding total entropy to the sum of the tight submodular slacks exposes the same ray there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Quantum-recognition:th:full}]\label{argument:Quantum-recognition:th:full}
Run a proposed affirmative procedure in parallel on the finite list for $w$. If $w=1$, Proposition~\ref{Quantum-recognition:prop:word} rules out every candidate, even on the specified projection. If $w\ne1$, Proposition~\ref{Quantum-recognition:prop:positive} guarantees acceptance of at least one. No classification of the other candidates in this case is needed. Proposition~\ref{Quantum-recognition:prop:finite} and Lemma~\ref{Quantum-recognition:lem:expose} verify the promises. The procedure would semidecide nontriviality, while relator enumeration semidecides triviality. This contradicts the choice of $G_0$.
\end{proof}

\section{Prescribing only joint entropies of pairs}\label{Quantum-recognition:sec:pairs}
For each nonempty $U\subseteq V$ use a party type $U$ with singleton value $r_U=R(U)$. Prescribe $R(U\cup W)$ on measured pairs of types $U,W$, allowing $U=W$. Additional vertices called anchors have singleton zero and the corresponding joint values. All singleton values will be inferred from pairs.

For the $R$ produced in Proposition~\ref{Quantum-recognition:prop:positive}, evaluate the same linear maps and give each party the tuple indexed by its type. Use a uniform input and pure anchors. The uniform superposition on the resulting code is a pure stabilizer state on the measured parties themselves. Deleting any two outputs leaves a party of type $V$, hence the whole input. Thus its measured marginals are diagonal and coincide with those of the classical law. Normalize as before. Coherent or classical flags give unscaled sequences in the respective models.

We will use two elementary observations. Along a measured path $a,b,c$ of length two, weak monotonicity gives
\begin{equation}\label{Quantum-recognition:eq:wm}
                        S(a)+S(c)\le S(ab)+S(bc).
\end{equation}
On the graphs below this bounds every singleton. Subadditivity and compactness therefore lift a convergent sequence of measured data to a limiting full table. Second, suppose that in a lift all copies of one type have the same singleton and pair value within that type. Discard one copy of each type. As in Lemma~\ref{Quantum-recognition:lem:force}, the restriction to the remaining parties is monotone and repeated copies may be substituted for one another.

\subsection{Recovering unions}
First measure all pairs, using $M$ copies per type and three anchors. The three zero pairs force zero anchor singletons by \eqref{Quantum-recognition:eq:wm}. Araki--Lieb and subadditivity then recover all other singletons. In the monotone restriction let $C(U)$ be a representative of type $U$. For $W\subseteq U$ we have $S(C(W)\mid C(U))=0$. Consequently, writing $D=C(U\cup W)$, we obtain
\begin{equation}\label{Quantum-recognition:eq:union}
 S(C(U)C(W)\mid D)=0,\qquad S(D\mid C(U)C(W))=0 .
\end{equation}
The second equality follows because the pair and $D$ have the same entropy. The assertion for equal or nested types uses just the inclusions. Induction recovers every union from its singleton types. Their repeated table is therefore $R(\pi\,\cdot\,)$ on at least $M-3$ copies. The proofs of Propositions~\ref{Quantum-recognition:prop:word} and~\ref{Quantum-recognition:prop:finite} apply, also for finite data after division by any positive scale.

Lift the summands of a decomposition of the pair data to $\BB_T$. Their sum is prescribed only on measured edges. Both lifts have vanishing anchors. Fix a copy $b$ and put $d_a=S(b\mid a)$ for three other copies $a$ of its type. Weak monotonicity gives $d_a+d_c\ge0$ for $a\ne c$, with equality in the sum of the lifts. In each lift, for three distinct choices,
\[
                  2d_a=(d_a+d_c)+(d_a+d_e)-(d_c+d_e)=0.
\]
Each type has a common weight and the monotone restrictions apply.

Monotonicity passes the inclusions of \eqref{Quantum-recognition:eq:union} to both summands. Its second increment is then $S(D)-S(C(U)C(W))$, nonnegative in each and zero in sum. The two polymatroids on singleton types sum to $R$. Lemma~\ref{Quantum-recognition:lem:expose} makes each proportional to $R$, hence all measured entries proportional. Polyhedrality of $p_G(\BB_T)$ gives exposure.

\subsection{Four measurements per party}\label{Quantum-recognition:sec:four}
Let $d=2^{|V|}-1$ be the number of types. Choose $q\ge1$ and put $m=q(M+d)$. For each type take an alternating cycle on $4m$ vertices. Partition the vertices of each colour into pairs and for each pair add one vertex of the opposite colour adjacent to both members. Call the added vertices ports. There are $m$ ports of each colour. For each ordered pair of distinct types, join $q$ fresh left ports of the first to $q$ fresh right ports of the second by a matching. Within each type match the remaining left and right ports. All vertices now have degree three.

Add a cycle of fresh anchors with the same colour class sizes as the entire graph so far. On this cycle join even positions to positions three steps ahead, giving a cubic bipartite graph. Match each original vertex to a fresh anchor of opposite colour. The graph is simple, connected and $4$-regular. Edges between anchors have value zero. Edges to anchors read the singleton of their other endpoint by \eqref{Quantum-recognition:eq:wm} and Araki--Lieb.

We first prove that each type has a common singleton and internal pair value in every summand. At each cycle vertex $b$ of this type, take any two of its three same-type neighbours $a,c$ from the cycle and port construction. The three tight equations
\[
                 S(b\mid a)+S(b\mid c)=0
\]
force all three increments to vanish separately. Along cycle edges this applies in both directions, so all cycle weights agree. At a port the increments conditional on its two cycle neighbours are equal, since the reverse increments vanish and the neighbours have the same singleton. Their sum is zero, so both vanish. The same conclusions hold for an individual lift of the undecomposed data.

To propagate to unmeasured pairs choose a path in the type whose internal vertices are on the cycle. Suppose $a$ is the starting point, $b$ the current internal vertex and $c$ the next. Choose a third same-type neighbour $z$ of $b$ distinct from $a,c$. With $r$ the common weight, induction gives
\[
  S(ac)\le S(abc)\le S(ab)+S(bc)-S(b)=r.
\]
The first inequality uses $S(b\mid ac)\ge-S(b\mid z)=0$. The reverse bound is \eqref{Quantum-recognition:eq:wm} with middle vertex $a$. Discard one spare vertex in each type, chosen from the cycle. Substitution now recovers every intertype pair from its measured port pair. The union and exposure arguments above apply without further changes.

\subsection{Removing short cycles}\label{Quantum-recognition:sec:girth}
Take an integer $g\ge\max\{5,\lceil\log(M+d)\rceil\}$ and $q=100\cdot4^g$. The number of vertices is $12md\le\exp(Cg)$ for an absolute $C$. Keep the original cycles and the anchor cycle fixed. Classify movable edges by their endpoint roles and colours, including the type of each nonanchor endpoint. The roles are cycle vertex, port and anchor. Each movable class has at least $q$ edges. For edges between ports distinguish the two ordered types, including equal types.

If the shortest cycle has length $\ell<g$, it contains a movable edge $xy$. Choose another edge $uv$ of its class with $x,u$ on the same side and both endpoints farther than $g$ from $x$ and $y$. The two radius-$g$ balls meet at most $16\cdot3^g<q$ edges by the degree bound. Replace $xy,uv$ by $xv,uy$. A new cycle using just one of these edges has length greater than $g$. A cycle using both either runs between the two distant pairs by an old path or uses alternative paths for $xy$ and $uv$, each of length at least $\ell-1$. Thus no cycle of length at most $\ell$ is created, and one disappears. Iterating at each length terminates. All incidence requirements in Section~\ref{Quantum-recognition:sec:four} survive, including the connections to the anchor cycle.

\begin{proof}[Proof of Theorem~\ref{Quantum-recognition:th:pair}]\label{argument:Quantum-recognition:th:pair}
Apply the same finite-list argument as for Theorem~\ref{Quantum-recognition:th:full}, using the two pair constructions. In each case \eqref{Quantum-recognition:eq:wm} lifts limits, and the repeated table recovered by \eqref{Quantum-recognition:eq:union} suffices for the word and finite-state arguments. The graph and all entries can be constructed effectively.
\end{proof}

\begin{corollary}\label{Quantum-recognition:cor:order}
For every fixed $r\ge2$ the promise distinction and exposure in Theorem~\ref{Quantum-recognition:th:pair} hold when the input consists of all joint entropies of order $r$ alone, with the same range of values.
\end{corollary}
\begin{proof}\label{argument:Quantum-recognition:cor:order}
Use $M+r$ copies per type and $r+1$ anchors. Prescribe on each $r$-set the rank of the union of its nonanchor types. The complement retains a full input, so both witnesses above work. For distinct $a,c$ and $r-1$ other sites $B$, weak monotonicity gives
\[
                       S(a)+S(c)\le S(aB)+S(cB).
\]
This bounds all singletons for limit extraction and forces the anchor singletons to vanish by taking all sites in the comparison to be anchors. Padding by anchors recovers every singleton and pair. This also works at finite scale. In a decomposition the anchor equalities pass to both lifts. The pair argument makes each type weight proportional to its rank. For a given $r$-set choose the discarded copies outside it. On the remaining monotone restriction the union argument determines its entropy with the same multiplier. This proves exposure.
\end{proof}

The repeated triples in the full construction have positive tripartite information, so they violate monogamy of mutual information for ordinary undirected graph cuts. The distinction between the two models persists even though the positive witnesses here come from linear maps.

\section{No computable lower bound for the distance}

In the preceding constructions a finite permutation model gives a rational entropy vector that is exactly the same in every characteristic. This property holds before passage to a limit and extends to composite alphabets.

\begin{theorem}\label{Quantum-recognition:margin}
Consider separately full observation, observation through order six, the two pair problems of Theorem~\ref{Quantum-recognition:th:pair}, and observation of order $r$ alone for any fixed $r\ge2$. Write $P$ for the observation map. For every total computable function $\delta\colon\mathbb N\to\mathbb Q_{>0}$, at arbitrarily large party counts $n=|T|$ there are negative instances $x$ of the respective constructions and one rational full vector $y$ such that
\[
        0<\operatorname{dist}_\infty(x,P\QQ_T)
          \le \|x-Py\|_\infty <\delta(n).
\]
There is a single integer $c\ge1$ such that in every integer base $b\ge2$ a finite pure state has flat marginal spectra of ranks $b^{c y(A)}$ for all $A$. For prime $b$ it is a stabilizer state. In each pair problem and for order $r$ alone, the same observations $Py$ also have a classical realization at these scales.
\end{theorem}
\begin{proof}\phantomsection\label{Quantum-recognition:pf:margin}
Choose arbitrary permutation matrices of size $c$ for the letters in the construction of Proposition~\ref{Quantum-recognition:prop:positive}. Work over $\mathbb Z/b\mathbb Z$, retaining the copies, tuples and anchors prescribed by the observation problem. For a subset of outputs the kernel equations on the $6c$ scalar inputs are equalities between variables and equations setting variables to zero. Identify equal variables and count the classes not set to zero. If this count is $a_A$, the projection of the image subgroup onto $A$ has size $b^{d_A}$ with $d_A=6c-a_A$.

The coset argument of Proposition~\ref{Quantum-recognition:prop:positive} uses only addition. For the uniform superposition on the image subgroup the Schmidt rank is the product of the two projected sizes divided by the size of the subgroup, with equal nonzero Schmidt weights. Thus
\[
                 y(A)=(d_A+d_{A^c}-d_T)/c
\]
works for every $b$. In the last three observation problems the complement of each observation recovers the whole image. The uniform classical law therefore gives the same observed values. In all cases $y\in\bigcap_p\KK_T(p)$. These rational vectors are effectively enumerable by running through $c$ and the permutations.

For a word $w$, form the finite list of candidates and search in parallel for a vector as above within strict tolerance of any candidate. When $w\ne1$, the common sequence of Proposition~\ref{Quantum-recognition:prop:positive} ensures success. When $w=1$, every candidate lies outside $P\QQ_T$ and has strictly positive distance from it. Indeed the singleton bounds in the proofs above give bounded full tables along any convergent sequence of observations, so a subsequence lifts the limit. This includes the fixed-order case by weak monotonicity on two sets sharing $r-1$ parties.

If successes for $w=1$ were confined to bounded $n$, only finitely many successful negative inputs could occur, since the entries are bounded and the observation patterns are finite at each $n$. Exclude these inputs from the search by a finite list. This cannot remove a positive witness for $w\ne1$, since that witness belongs to $P\QQ_T$. The resulting procedure semidecides nontriviality, a contradiction. Existence of the finite exclusion list would suffice, independently of whether one could find it effectively.
\end{proof}

\begin{corollary}\label{Quantum-recognition:bits}
In each observation model of Theorem~\ref{Quantum-recognition:margin}, every excluded instance furnished there has a strict homogeneous integer separator. No total computable function of the input length bounds the minimum bit length of such a separator. The assertion holds even for the largest bit length of one coefficient.
\end{corollary}
\begin{proof}
Write $C=P\QQ_T$ and let $m$ be the number of observations. The lifting bounds above give $x\notin\overline C$. Take a real linear form nonnegative on $\overline C$ and negative at $x$. Add a sufficiently small positive multiple of $\sum_i z_i$. On $\overline C\cap\{\sum_i z_i=1\}$ this gives strict positivity with a uniform margin, by nonnegativity of entropy and compactness. Approximate the coefficients by rationals and clear denominators.

If a total computable bound $B$ existed, take computable upper bounds $M(n),L(n)$ for the number of coordinates and the encoding length of these bounded-entry instances on $n$ parties. Set
\[
 b(n)=\max_{j\le L(n)} B(j),\qquad
 \delta(n)=\frac{1}{2M(n)2^{b(n)}} .
\]
Choose $x,y$ by Theorem~\ref{Quantum-recognition:margin}. For an integer separator $a$ with coefficients of at most $b(n)$ bits, $a\cdot x\le-1$ by integrality and $a\cdot Py\ge0$. Hence
\[
 1\le a\cdot(Py-x)
 \le M(n)2^{b(n)}\|Py-x\|_\infty<\tfrac12 .
\]
This contradiction uses growing party count.
\end{proof}
\begin{research}\label{question-2}
For which minor-closed graph classes is membership in the projection to measured pairs decidable? Does the undecidability persist on planar graphs of maximum degree four, or can separators of planar graphs be used to construct a decision procedure?
\end{research}

\appendix
\def\theHsection{III.appendix.\Alph{section}}
\section{Extending a repeated table along a path}\label{Quantum-recognition:sec:appendix}\label{argument:Quantum-recognition:lem:path}

We prove Lemma~\ref{Quantum-recognition:lem:path}. The spectral comparisons and the tests below specialize Barez \cite[Sections 4--5]{Barez}, including the operator from Berta, Fanizza and Fraser \cite[Lemma 4]{BFF}. In the repeated table every full conditional increment is zero. This permits the use of weak monotonicity with one unused copy at the end of the proof.

Fix the path before taking limits. For each edge start with a separate purification of the same repeated quantum system. The task is to identify the two site blocks at an internal vertex while keeping each edge table. A projection on one pair of copies of the site controls the probability of this identification. Further tests connect the registers on which entropies are read. These tests have to preserve two different matrix norms across each cut.

\subsection{Spectral comparisons}
Take a sequence of finite reference states whose tables converge to the hypothesis of Lemma~\ref{Quantum-recognition:lem:path}. At each stage use sufficiently many independent copies $n$ of the state. Write $\omega$ for this tensor power, $\psi$ for a purification, $H(X)$ for the limiting entropy per copy and $\cst a=2^{na}$. Use $A\lesssim B$ for $A\le 2^{o(n)}B$, with the positive semidefinite order for operators. For each needed block $X$ there is a spectral projection $\Pi_X$ of $\omega_X$ with reference mass $1-o(1)$, rank $\lesssim\cst{H(X)}$ and eigenvalues on it of size $2^{-nH(X)+o(n)}$. This follows by the weak law for each fixed finite state and a diagonal choice of $n$ for finitely many blocks. A fixed ordered product of high-probability projections preserves $\psi$ up to $o(1)$ in norm by telescoping.

For this proof say that a positive operator $M$ has cost at most $a$ if its spectral projection onto eigenvalues at least $\cst{-a-\eta}$ has reference mass tending to one for every $\eta>0$. One may then take $\eta$ decreasing slowly to zero. Upper bounds on costs add for products on disjoint registers, even under a correlated reference state. A lower bound $M\ge 2^{-na-o(n)}Q$ for a high-probability projection $Q$ suffices. Indeed the bad projection $P$ of $M$ at slack $\eta$ satisfies $\|PQ\|^2\le 2^{-n\eta+o(n)}$. Compressing by another high-probability projection $D$ preserves the cost bound. Apply the same argument to $DMD$ using $\|PDQ\|$ and $DQ\psi=\psi+o(1)$.

\begin{lemma}\label{Quantum-recognition:lem:trace}
If $M$ on $XY$ has cost at most $a$, then $\tr_X M$ has cost at most $a-H(X\mid Y)$. The partial expectation against $\omega_X$ has cost at most $a+I(X:Y)$.
\end{lemma}
\begin{proof}\label{argument:Quantum-recognition:lem:trace}
Let $P$ be the bad projection of $\tr_X M$ at slack $\eta$, and $Q$ the good projection of $M$ at slack $\eta/2$. Put $\phi=\Pi_Y\Pi_{XY}\psi$. Denote reduced operators of a possibly unnormalized vector by subscripts. Since $\Pi_Y\lesssim\cst{H(Y)}\omega_Y$, the joint spectral cutoff gives
\[
            \phi_{XY}\lesssim \cst{-H(X\mid Y)}I_X\otimes\omega_Y.
\]
With identity factors suppressed,
\begin{align*}
|\langle\psi,QP\phi\rangle|^2
 &\le \cst{a+\eta/2}\tr(MP\phi_{XY}P)\\
 &\lesssim \cst{a+\eta/2-H(X\mid Y)}
            \tr((\tr_X M)P\omega_Y P)
 \le 2^{-n\eta/2+o(n)}.
\end{align*}
The inner product differs by $o(1)$ from the reference probability of $P$. For the second assertion compress on $X$ by $\Pi_X$ and use $\omega_X\ge 2^{-nH(X)-o(n)}\Pi_X$ under partial expectation. The added cost is $H(X)$.
\end{proof}

We also need a reverse comparison. On a vector within $o(1)$ of a reference purification, apply an effect of cost at most $a$ disjoint from $X$ and trace to $X$. Here applying the effect means inserting its square root on the vector. The resulting operator dominates
\begin{equation}\label{Quantum-recognition:eq:reverse}
          2^{-n(a+H(X))-o(n)}D_X
\end{equation}
for a high-probability projection $D_X$. Replace the effect below by its good projection times $2^{-na-o(n)}$. After that projection the marginal is trace-close to $\omega_X$. Its largest $\rk\Pi_X$ eigenvalues carry mass tending to one by the variational principle. Those among them below $\cst{-H(X)-\eta}$ have total mass $o(1)$ for fixed $\eta>0$. Let $\eta$ decrease slowly. Trace closeness gives the reference probability assertion.

\subsection{Two tests}
For disjoint copies $X,Y$ of the same bundle of labels of rate $b$ put $Q=\Pi_X\otimes\Pi_Y$. Let $P_{XY}$ be the spectral projection of $Q\Pi_{XY}Q$ on $[1/2,1]$. It has high probability by telescoping, rank $\lesssim\cst b$ and support in $Q$. Moreover
\[
 P_{XY}\le2Q\Pi_{XY}Q\lesssim\cst b Q\omega_{XY}Q,\qquad
          \tr_X P_{XY}\lesssim I_Y,\quad \tr_Y P_{XY}\lesssim I_X.
\]
For the first partial trace, drop the $X$ cutoff under the trace and use the upper typical eigenvalue on $Y$. The other case is symmetric.

For four disjoint occurrences $U,W,L,J$ of one label define a positive contraction on $UW$ by
\[
 T_0=\cst1\,\mathbb E_{\omega_{LJ}}(P_{UL}P_{WJ}),\qquad
                 T=T_0/\max(1,\|T_0\|_\infty).
\]
The denominator is subexponential. Dropping one projection leaves a single average of norm $\lesssim\cst{-1}$ before multiplication by $\cst1$, by typical support and the partial trace bound. Tracing out $U,W$ separately gives $\tr T\lesssim\cst1$. Lemma~\ref{Quantum-recognition:lem:trace} gives $T$ cost at most zero since $I(UW:LJ)=1$. The same holds for $T^2$.

\begin{lemma}\label{Quantum-recognition:lem:norm}
Across any bipartition respecting the individual registers, applying $T$ to a vector increases the operator and nuclear norms of its coefficient matrix by factors at most $2^{o(n)}$.
\end{lemma}
\begin{proof}\label{argument:Quantum-recognition:lem:norm}
If both registers lie on the same side this is contractivity. Otherwise purify $\omega_{LJ}$ to a vector $q$, and take an orthonormal basis $(j)$ on $L,J$ and the purifying system. Up to a scalar at most one the matrix map is $Z\mapsto\sum_j F_j Z G_j^{\mathsf T}$ with
\[
 F_j=\cst{1/2}\langle q|P_{UL}|j\rangle,\qquad
 G_j=\cst{1/2}\langle j|P_{WJ}|q\rangle .
\]
We have $\sum_j F_jF_j^*\lesssim I$ by idempotence and the single average, while
\[
 \sum_j G_jG_j^*=\cst1\tr_J\big(P_{WJ}(I\otimes\omega_J)P_{WJ}\big)
                \lesssim\tr_J P_{WJ}\lesssim I .
\]
Factor the map as a block row of $F_j$, a block diagonal repeating $Z$ and a block column of $G_j^{\mathsf T}$. This proves the operator norm estimate with arbitrary spectators. Nuclear norm duality applies because the map is self-adjoint in the Hilbert--Schmidt inner product by Hermiticity of $T$.
\end{proof}

\subsection{Registers and compression}
Take one independent purified tensor power per edge, called a packet. Reserve one control bundle at each end of a packet, with one copy of each site label. At each internal site apply $P$ between its two control bundles. Use the following disjoint data registers in a packet.
\begin{enumerate}
\item For every nonempty subset $Z\subseteq V$ take a group with one occurrence of every member of $Z$.
\item For each label make a separate group of copies of that label, called its hub. Match every occurrence in the subset groups by $T$ to its own port in the hub. For each shared site label match one further hub port to a fresh port in the neighbouring hub.
\item Enlarge each hub to at least four ports, matching any extra ports to unused individual dummy registers. Every data register thus has one mate outside its group.
\end{enumerate}
The auxiliary $L,J$ used to define a match specify only its matrix. Use disjoint template positions for packets of opposite parity, so adjacent interfaces also use disjoint registers in the common reference state. In each parity a label occurs in at most $2^{|V|}$ subset groups, needs as many hub ports, at most two link ports and a bounded number of controls and dummy registers. The stated number of copies covers both parities and two spare reference positions per label. It is independent of path length.

Within each packet first project typically on the two controls jointly and then separately. On the data project on each group and then on its individual members. The resulting vector $v_i$ is $o(1)$-close to the original purification. Across each group or single data register of rate $b$ its squared Schmidt coefficients have maximum $\lesssim\cst{-b}$ and number $\lesssim\cst b$. Indeed a parent cutoff commutes with its original marginal, so before a child cutoff the marginal is bounded by the original one after tracing out the other descendants. Subsequent projections act on one side of the cut and cannot increase the matrix norm or rank. Independence of the site types gives the joint control bound
\begin{equation}\label{Quantum-recognition:eq:controls}
 (v_i)_{\rm controls}\lesssim
 \cst{-b_{\rm left}-b_{\rm right}}\Pi_{\rm left}\otimes\Pi_{\rm right}.
\end{equation}

\subsection{The probability of the tests}
Apply all tests to the product of the compressed vectors. Their physical supports are disjoint. Let $B$ be the sum of the entropies of the internal sites and $p$ the final squared norm. We claim
\begin{equation}\label{Quantum-recognition:eq:success}
                           p=2^{-nB+o(n)} .
\end{equation}
For the upper bound drop all $T$ contractions. Use \eqref{Quantum-recognition:eq:controls} in each packet. Each internal $P$ has rank $\lesssim\cst b$ against two factors $\cst{-b}$, and a free end contributes at most a subexponential factor.

For the lower bound propagate the incoming effect from the left, starting with the identity. In one packet let $K$ consist of the right control and all data ports matched to the next packet, and let $K'$ be the next incoming interface. If the incoming effect has cost at most $a$, adjoining all within-packet squared matches preserves this bound by disjointness. Formula~\eqref{Quantum-recognition:eq:reverse} gives an outgoing density $D$ on $K$ satisfying
\[
              D\ge 2^{-n(a+b)-o(n)}Q_K,\qquad H(K)=b ,
\]
where $Q_K$ has high reference probability. Here the control contains the whole site and the other ports repeat its labels. The link effect $W$ on $KK'$ is the product of $P$ and the squared cross matches. It has cost at most zero in the common template. The next incoming effect is
\[
 \tr_K\big((D^{1/2}\otimes I)W(D^{1/2}\otimes I)\big)
 \ \ge\ 2^{-n(a+b)-o(n)}\tr_K(Q_K W Q_K).
\]
The inequality follows by positivity and linearity in $D$ under partial trace. Compressing $W$ preserves its cost bound. Since $H(K\mid K')=0$, Lemma~\ref{Quantum-recognition:lem:trace} gives the new incoming cost at most $a+b$. At the last packet the remaining effect has expectation at least $2^{-nB-o(n)}$ on the close vector, proving \eqref{Quantum-recognition:eq:success}.

\subsection{Recovering the table}
After the control tests alone, the unnormalized marginal on all data of a fixed packet $i$ satisfies
\begin{equation}\label{Quantum-recognition:eq:local}
           D_{i,{\rm data}}\lesssim\cst{-B}(v_i)_{\rm data}.
\end{equation}
Trace out all other packets' data and bound their controls by \eqref{Quantum-recognition:eq:controls}. A link disjoint from $i$ contributes $\cst{-b}$ by rank. At a link meeting $i$ the opposite factor $\cst{-b}$ remains since tracing its typical projection against $P$ gives at most a subexponential multiple of the identity. Free ends cost at most subexponential factors. This proves the operator inequality even at an end packet.

For a group or singleton of rate $b$, the squared operator norm of the coefficient matrix is thus $\lesssim\cst{-B-b}$. Its squared nuclear norm is $\lesssim\cst{-B+b}$ by rank times trace. Both bounds survive all matches by Lemma~\ref{Quantum-recognition:lem:norm}. On normalizing, its entropy per copy tends to $b$, since
\[
       -\log_2\|\rho\|_\infty\ \le S(\rho)\le 2\log_2\tr\sqrt\rho .
\]
For a matched pair let $D$ be its unnormalized density immediately before its own $T$, with the other tests done. Its trace is $\lesssim\cst{-B}$. By Schatten Cauchy--Schwarz,
\[
          \|T\sqrt D\|_1^2\le\tr(T)\tr(TD)\lesssim\cst{1-B}.
\]
Together with \eqref{Quantum-recognition:eq:success} this gives pair entropy rate at most one.

Take a subsequence on which all normalized data entropies converge, using subadditivity and the singleton bounds. Write $S$ for the limit. Each singleton has value one. Conditional increments within any one group are nonnegative by weak monotonicity using the external mate. Hence any two ports in a hub have pair entropy one, since the whole hub has entropy one. Each hub port has another such port and an external mate. Weak monotonicity now gives equality for every matched pair.

Join any two subset occurrences of the same site label by a path through their hubs, using the cross match if needed. The same construction works for an edge label within its packet. At each internal port there is a third neighbour distinct from the first vertex and the next port since the hub has at least four members. The path argument of Section~\ref{Quantum-recognition:sec:four} gives pair entropy one at the ends. Restrict to subset occurrences. The external hub mate gives monotonicity, so copies may be substituted freely. Choosing one representative per site or edge label recovers each local table from its subset groups.

Finally select the group for $U_0U_1$ in every packet. Before the tests the squared operator norm across the union of these groups is bounded by the product of their individual bounds $\cst{-b_{\rm left}-b_{\rm right}}$ up to subexponential factors. The controls act on the other side and all matches preserve the bound by Lemma~\ref{Quantum-recognition:lem:norm}. After normalization the entropy rate is at least the sum of the two endpoint rates over all edges minus $B$. This counts each site once. Substitution and subadditivity give the reverse inequality, proving joint independence and Lemma~\ref{Quantum-recognition:lem:path}.
\endgroup
\par\medskip

\par\Needspace{7\baselineskip}

\end{document}